\documentclass[11pt,reqno]{amsart}
\usepackage[letterpaper,textwidth=6.12in,textheight=8.92in,centering,
  headheight=14pt,headsep=19pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{lmodern,microtype,tikz}
\definecolor{ink}{RGB}{25,53,85}
\usepackage[unicode,bookmarksnumbered,colorlinks,allcolors=ink,
  pdfdisplaydoctitle]{hyperref}
\newcommand{\articlekeywords}{Topological quantum computing,
  Leakage-free entangling gates, \mbox{Braiding universality}, Non-Abelian anyons,
  Braid group representations, Modular tensor categories}
\hypersetup{pdftitle={Leakage-free entangling gates and braiding universality},
  pdfauthor={Kachon Ng},
  pdfsubject={Exact controlled-Z by braiding and counterexamples to two conjectures of Cui et al.},
  pdfkeywords={\articlekeywords}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\cC}{\mathcal C}
\newcommand{\cD}{\mathcal D}
\newcommand{\cF}{\mathcal F}
\newcommand{\cK}{\mathcal K}
\newcommand{\cM}{\mathcal M}
\newcommand{\cW}{\mathcal W}
\newcommand{\U}{\mathrm U}
\newcommand{\SU}{\mathrm{SU}}
\newcommand{\PU}{\mathrm{PU}}
\newcommand{\PB}{\mathrm{PB}}
\newcommand{\CZ}{\mathrm{CZ}}
\newcommand{\su}{\mathfrak{su}}
\newcommand{\sli}{\mathfrak{sl}}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\tW}{\widetilde W}
\DeclareMathOperator{\Stab}{Stab}
\DeclareMathOperator{\Hom}{Hom}

\DeclareMathOperator{\Rep}{Rep}
\DeclareMathOperator{\VecCat}{Vec}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Bil}{Bil}
\allowdisplaybreaks[1]

\title[Leakage-free entangling gates and braiding universality]
 {Leakage-free entangling gates\\and braiding universality}
\author{Kachon Ng}
\email{kachonng.wjj@gmail.com}
\date{}

\begin{document}

\begin{abstract}
We disprove both directions of each of Conjectures 5.1 and 5.2 of
Cui, Tian, Vasquez, Wang and Wong (2019). Neither finiteness of all
braid images nor integrality of the squared quantum dimension is
necessary or sufficient for an anyon type to admit a leakage-free
entangling braid. We also refute their proposed incompatibility
of such gates with braiding universality. The fundamental anyon
generates the prime modular category \(\mathrm{SU}(2)_{14}\)
and is braiding universal. A triple of total spin~\(\tfrac12\)
admits universal single-qubit braiding. On two such triples of
combined vacuum charge a 32-crossing pure braid realizes
controlled-\(Z\) exactly without leakage. Cabling gives projectively
dense groups of leakage-free gates on arbitrarily large registers.
The standard electric charge in the quantum double of \(S_3\)
satisfies both criteria, yet every braid preserving an admissible
two-block code acts locally up to a swap.
\end{abstract}
\maketitle

\section{Introduction}

Each of Conjectures~5.1 and~5.2 of Cui et al.\ \cite{Cui} fails
in both directions. The fundamental anyon of
\(\SU(2)_{14}\) admits a leakage-free entangling braid despite its
infinite three-strand image and nonintegral squared quantum dimension.
The two-dimensional electric charge of \(D(S_3)\) has finite
braid images yet admits no such gate.

In their conclusion, Cui et al.\ \cite[\S5.3]{Cui} further conjecture
that a theory admits such gates if and only if it fails to be
braiding universal.
The level-fourteen example refutes the forward implication.
Universal single-qubit braiding and an exact leakage-free
controlled-\(Z\) coexist for the same generating anyon in an
indecomposable model.

Let \(a\) be the spin-\(\tfrac12\) object of \(\SU(2)_{14}\).
A triple of charge \(a\) encodes one qubit. For two triples of
combined vacuum charge \(\one\), write
\[
 V=\Hom(a,a^{\otimes3})\simeq\C^2,\qquad
 H=\Hom(\one,a^{\otimes6})=C\oplus\C\ell,\qquad C=V\otimes V.
\]
Both triples have spin \(\tfrac12\) on \(C\) and \(\tfrac32\) on
the leakage line, where \(\|\ell\|=1\). The product basis \(\ket{ij}\)
records the spins of pairs \(1,2\) and \(5,6\), respectively.
Write \(\rho\) for the braid action on \(H\) and
\(\Stab(C)=\{\beta\in B_6:\rho(\beta)C=C\}\).

\begin{theorem}\label{thm:CZ}
In the ribbon convention of Section~\ref{sec:twist}, the pure braid
\begin{equation}\label{eq:Gamma}
 \Gamma=\sigma_5^{10}\sigma_3^{-5}
           (\sigma_2\sigma_1^2\sigma_2)^3\sigma_3^{-5}
\end{equation}
acts in the basis \((\ket{00},\ket{01},\ket{10},\ket{11},\ell)\) by
\begin{equation}\label{eq:physical}
 \rho(\Gamma)=\diag(1,1,1,-1,e^{-\pi i/8}).
\end{equation}
The projective images of \(B_3\) on \(V\), of \(\Stab(C)\) on \(C\)
and of \(B_6\) on \(H\) are dense in \(\PU(2)\), \(\PU(4)\) and
\(\PU(5)\), respectively, even for pure braids. The object \(a\)
generates \(\SU(2)_{14}\), which has no nontrivial Deligne
decomposition even as a fusion category.
\end{theorem}

This is the type \(1\) encoding of \cite[\S5.1]{Cui}.
At level fourteen the Jones density theorem of Freedman, Larsen
and Wang \cite[Theorem~0.1]{FLW} gives projective density in every
nonzero fusion sector of \(a^{\otimes m}\) for \(m\ge3\).
In their notation the parameters are \((2,16)\) and the spin-\(j/2\)
sector corresponds to the two-row diagram with row lengths
\((m+j)/2,(m-j)/2\).
Thus \(a\) is braiding universal in the sense of Rowell and Wang
\cite[Definition~5.3 and Theorem~5.1]{RW}. We regard a theory with a
braiding-universal tensor generator as braiding universal. Here
that generator itself realizes the exact entangling gate.

\subsection*{Two proposed criteria}
Let \(a\) now be a simple object of quantum dimension \(d_a\) in
a unitary modular tensor category \(\cC\) with unit \(\one\).
For a simple charge \(z\) write
\[
 V_z^a(m)=\Hom_{\cC}(z,a^{\otimes m}),\qquad
 \rho^a_{m,z}\colon B_m\longrightarrow\U(V_z^a(m)).
\]
The Artin generator \(\sigma_i\) acts by the positive crossing of
strands \(i,i+1\). We compose from right to left and suppress
associators.
Following \cite[Fig.~8]{Cui}, take \(n>1\), simple objects \(b,c\) with
\(V_b^a(n)\ne0\), and an isometry \(t\colon c\to b\otimes b\). Each block of length
\(n\) has charge \(b\) and the two blocks together have charge \(c\).
Their code \(C_t\) is the image of
\begin{equation}\label{eq:code}
 \iota_t\colon V_b^a(n)\otimes V_b^a(n)\longrightarrow V_c^a(2n),
 \qquad f\otimes g\longmapsto(f\otimes g)t .
\end{equation}
The formula \(f^*g=\langle f,g\rangle\,\mathrm{id}_b\) shows that
\(\iota_t\) is isometric. Both local spaces are the full multiplicity
spaces. The choice of \(t\) specifies a copy if \(c\) occurs more than
once in \(b\otimes b\). The couplings in our main counterexamples are
unique up to phase, including every admissible coupling for the
electric charge.

A braid is \emph{leakage-free} if its action preserves \(C_t\).
Intermediate states may leave \(C_t\). Its gate on \(C_t\) is
\emph{entangling} if some product vector is sent to a vector of Schmidt
rank at least two. We allow braiding alone, without ancillary anyons
or measurements. Consider the following two properties of \(a\).
\begin{itemize}
\item[\(P(a)\)] For some \(n,b,c,t\) as above, a braid in \(B_{2n}\)
is leakage-free and entangling.
\item[\(F(a)\)] For every \(m\ge1\) and every output \(z\), the image
of \(\rho^a_{m,z}\) is finite.
\end{itemize}
For fixed \(m\) there are only finitely many sectors, so the latter
condition is equivalent to finiteness on each tensor power.
With this convention for the unlabelled vertex of Fig.~8,
the conjectures of \cite[\S5.2]{Cui} read
\begin{align*}
 \text{Conjecture 5.1}\qquad & P(a)\ \Longleftrightarrow\ F(a),\\
 \text{Conjecture 5.2}\qquad & P(a)\ \Longleftrightarrow\ d_a^2\in\Z .
\end{align*}

\begin{theorem}\label{thm:double}
In the untwisted quantum double \(\cD=\Rep D(S_3)\) let \(E\) be the
standard two-dimensional electric charge. On every code
\eqref{eq:code} for \(E\) with local dimension at least two,
\begin{equation}\label{eq:stabilizer}
 \Stab(C_t)=\pi^{-1}(K_n),\qquad
 \pi\colon B_{2n}\to S_{2n},\qquad K_n=(S_n\times S_n)\rtimes S_2,
\end{equation}
where \(\pi\) records the permutation and \(K_n\) preserves the
unordered pair of blocks. Every such braid acts by local unitaries
and a possible interchange of the blocks.

A second simple object \(X\) of dimension two generates a fusion
subcategory tensor equivalent to the one generated by \(E\), under
an equivalence carrying \(X\) to \(E\). For each \(n\ge3\), taking \(a=b\) and \(c=\one\)
gives exactly the same subgroup \eqref{eq:stabilizer} for \(a=E\)
and \(a=X\). Yet \(\sigma_n^2\) acts trivially for \(E\) and entangles
for \(X\). Both types have finite braid images at every strand number.
\end{theorem}

\begin{corollary}\label{cor:both}
Both directions of each of Conjectures 5.1 and 5.2 are false, even
for noninvertible self-dual simple objects in unitary modular
categories that are indecomposable as fusion categories.
\end{corollary}

\begin{proof}
For the fundamental object in Theorem~\ref{thm:CZ}, the gate
\(\CZ=\diag(1,1,1,-1)\) entangles the product of two normalized
equal superpositions. The output coefficient matrix has determinant
\(-1/2\). The three-strand image is infinite and
\[
 d_a^2=4\cos^2(\pi/16)=2+\sqrt{2+\sqrt2}\in(3,4).
\]
Thus neither condition is necessary. For \(E\) both hold, with
\(d_E^2=4\), yet Theorem~\ref{thm:double} shows
that no braid preserving an admissible code for \(E\) induces
an entangling gate. A one-dimensional local space cannot
support entanglement. Primeness of \(\cD\) is proved in
Section~\ref{sec:double}.
\end{proof}

The obstruction for \(E\) is specific to the anyon type.
Indeed, \(P(X)\) holds in the same theory for a particle
with identical fusion rules.

Finiteness and integrality agree in these examples. The property~F
conjecture, as formulated by Naidu and Rowell
\cite[Conjecture~2.3]{NR}, relates finite braid images to weak
integrality of a braided fusion category. In the unitary setting
Li and Ruan \cite[Corollary~1.2]{LR} prove that \(F(a)\) implies
\(d_a^2\in\Z\). We check both conditions directly.

\subsection*{The role of the encoding}
A limit of braid matrices may preserve \(C\) even if every
approximant leaks. In Theorem~\ref{thm:CZ} each approximant can
preserve \(C\) exactly. Ainsworth and Slingerland \cite[\S3.3]{AS}
asked for the closure of the leakage-free image and observed that
one entangler and dense local gates suffice for projective density.
On \(m\) qubits encoded by \(2m+2\) anyons, \(3m-1\) pure braids
generate such a dense group, with exact controlled-\(Z\) on adjacent
pairs (Corollary~\ref{cor:register}).

The standard six-anyon Fibonacci code likewise has dimension four
in a five-dimensional vacuum sector.
Its stabilizer acts by local gates and a possible swap, as shown
in the author's earlier preprint \cite[Theorem~1.1]{Ng}.
That result alone does not decide \(P(\tau)\) for the Fibonacci
anyon \(\tau\), since \(P\) allows all \(n,b,c,t\).

The construction in Section~\ref{sec:twist} starts from the
two-dimensional space in which the middle crossing mixes a logical
state with the leakage state. Xu and Taylor \cite[Fig.~2(a)]{XT} used
such a reduction for a controlled phase. In the Fibonacci model,
Cui et al.\ \cite[\S4.1 and Theorem~4.6]{Cui} used the two braids
\(\sigma_3\) and \(\sigma_2\sigma_1^2\sigma_2\) to approximate
a leakage-free entangler. Both appear in \eqref{eq:Gamma}.
A trace equation on the two-dimensional space
suffices for exact return. It is symmetric in two phases, whereas
the controlled phase depends on their order. Interchanging them
turns an elementary solution with a local gate into an entangling
one. This gives a controlled phase at every level \(k\)
with \(k+2>8\), \(4\mid k+2\) and \(3\nmid k+2\).

Section~\ref{sec:dense} treats density, longer registers and a pure
braid whose every nonzero power entangles (Corollary~\ref{cor:powers}).
Section~\ref{sec:double} gives a linking-number criterion for
entanglement (Proposition~\ref{prop:link}). Section~\ref{sec:products}
extends the construction to products (Proposition~\ref{prop:dihedral}).
Appendix~\ref{sec:prime} realizes all four failures in one prime
category (Theorem~\ref{thm:prime}).

\section{Interchanging the phases of a crossing and a full twist}
\label{sec:twist}

Put \(L=k+2\) and \(q=e^{\pi i/L}\), with \(L>8\). In
\(\SU(2)_k\) we label the simple objects by twice their spin, from
\(0\) to \(k\). The vacuum has label \(0\) and the fundamental object
\(a\) has label \(1\). We use the fusion rule, dimension, twists
and eigenvalues of a positive crossing
\begin{equation}\label{eq:data}
\begin{gathered}
 a\otimes j=(j-1)\oplus(j+1),\qquad d_a=q+q^{-1},\\
 \theta_j=q^{j(j+2)/2},\qquad R_0=-q^{-3/2},\qquad R_2=q^{1/2},
\end{gathered}
\end{equation}
omitting labels outside the range. All simples are self-dual.
See \cite[Appendix~A.3]{Poil} for these data in spin notation with
deformation parameter \(q^2\), and \cite[Theorem~4.2 and \S4.2]{Row} for the modular
categories. We use the same symbols \(V,H,C,\ell\) as at level
fourteen. Indeed \(a^{\otimes3}\) contains two copies of label \(1\)
and one of label \(3\), and a pair of triple charges can fuse to the
vacuum precisely when they agree, with multiplicity one.

Let \(W_j\) be the positive full twist on the first \(j\) strands.
The twist \(W_3\) acts by different scalars on the code and the
leakage line. We insert a power of it between two equal powers of
the middle crossing to cancel the leakage. Crossings within the
outer pairs then remove the single-qubit phases.

\begin{theorem}\label{thm:family}
Suppose \(L>8\), \(4\mid L\) and \(3\nmid L\). Choose integers \(r,h\) such that
\[
 r\equiv L/2+3\pmod L,\qquad rh\equiv1\pmod L .
\]
Then the pure braid
\begin{equation}\label{eq:family}
 G_{r,h}=\sigma_1^{-2r}\sigma_5^{-2r}
              \sigma_3^r W_3^h\sigma_3^r
\end{equation}
preserves \(C\) and acts there, up to a common phase, by
\[
 \diag(1,1,1,e^{-16\pi i/L}).
\]
This gate entangles. If \(16\mid L\), its \((L/16)\)th power is
controlled-\(Z\) up to phase.
\end{theorem}

\subsection*{The two-dimensional calculation}
Let \(P_i\) project onto the vacuum channel of strands \(i,i+1\).
We normalize the entire braid representation by dividing each
generator by \(R_2\), including on the leakage line. Thus
\[
 T_i=R_2^{-1}\rho(\sigma_i)=I+(\lambda-1)P_i,\qquad
 \lambda=-q^{-2}.
\]
With Jones parameters \((2,L)\) and \(q_{\mathrm{Jones}}=q^2\),
this is the generator of \cite[\S2, (1)]{FLW} divided by
\(q_{\mathrm{Jones}}\). For a braid of exponent sum \(w\), multiplication
by \(R_2^w\) recovers its ribbon matrix. Denote the normalized action of \(W_j\)
by \(\tW_j\). By balancing, its eigenvalue on the first \(j\)
strands of total label \(u\) is
\begin{equation}\label{eq:full}
 R_2^{-j(j-1)}\theta_u\theta_1^{-j}.
\end{equation}
In particular,
\[
 \tW_3=(\mu I_C)\oplus 1,\qquad \mu=q^{-6}=-\lambda^3.
\]

The middle crossing preserves the outer pair labels \(i,j\in\{0,2\}\).
On \(\ket{bc}\) these are \(i=2b\) and \(j=2c\).
After fusing strands \(3,4\) to the vacuum, the remaining fusion
space is \(\Hom(0,i\otimes j)\). Thus \(P_3\) has rank one when
\(i=j\) and rank zero otherwise. It acts by \(1,0,0\) on
\(\ket{00},\ket{01},\ket{10}\) and has rank one on the plane
\[
 \Pi=\operatorname{span}\{\ket{11},\ell\},
\]
where \(i=j=2\). Figure~\ref{fig:trees} shows the two relevant
fusion orders.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=10mm,y=7.5mm,line width=.52pt,line cap=round,
                    line join=round, every node/.style={font=\small,inner sep=2pt}]
\foreach \z in {0,6.9} {
 \begin{scope}[shift={(\z,0)}]
 \foreach \x in {0,...,5} \node[above] at (\x,3.25) {\(1\)};
 \draw (0,3.25)--(.5,2.5)--(1,3.25)
       (4,3.25)--(4.5,2.5)--(5,3.25);
 \end{scope}
}
\draw (.5,2.5)--node[left,xshift=-2pt,yshift=-2.5pt]{\(i\)}(1.25,1.45)--(2,3.25)
      (3,3.25)--(3.75,1.45)--node[right,xshift=2pt,yshift=-2.5pt]{\(j\)}(4.5,2.5);
\draw (1.25,1.45)--node[below left]{\(u\)}(2.5,.45)
                    --node[below right]{\(u\)}(3.75,1.45)
      (2.5,.45)--(2.5,-.1) node[below]{\(0\)};
\begin{scope}[shift={(6.9,0)}]
 \draw (2,3.25)--(2.5,2.5)--(3,3.25)
       (.5,2.5)--node[left,xshift=-2pt,yshift=-2.5pt]{\(i\)}(1.5,1.45)--node[right,xshift=2pt,yshift=-2.5pt]{\(v\)}(2.5,2.5);
 \draw (1.5,1.45)--node[below left]{\(j\)}(2.75,.45)
                   --node[right,xshift=2pt,yshift=-2.5pt]{\(j\)}(4.5,2.5)
       (2.75,.45)--(2.75,-.1) node[below]{\(0\)};
\end{scope}
\end{tikzpicture}
\caption{Two fusion orders with the same outer charges \(i,j\). On
the left \(u=1\) selects the code and \(u=3\) the leakage line.
On the right the middle crossing acts by \(R_v\). Only for \(i=j=2\)
is there a choice of internal label in either tree.}
\label{fig:trees}
\end{figure}

On \(\Pi\), put \(P=P_3|_\Pi\) and let \(Q\) project onto
\(\C\ket{11}\). Write
\[
 D(x)=I+(x-1)P,\qquad M(y)=I+(y-1)Q .
\]
Thus \(T_3|_\Pi=D(\lambda)\) and \(\tW_3|_\Pi=M(\mu)\).

\begin{lemma}\label{lem:trace}
On \(\Pi\) one has
\[
 \tr(D(\lambda)M(\mu))=\tr(D(\mu)M(\lambda))=0,\qquad
 \tr(PQ)=\frac{1}{d_a^2-1}.
\]
In particular \(T_3\) mixes the two lines of \(\Pi\).
For \(xy\ne0\), the matrix \(D(x)M(y)D(x)\) is diagonal precisely
when \(x=1\) or \(\tr(D(x)M(y))=0\). In the trace-zero case,
\begin{equation}\label{eq:cancel}
 D(x)M(y)D(x)=-xyM(y)^{-1}=\diag(-x,-xy).
\end{equation}
\end{lemma}

\begin{proof}
A full twist gives the first vanishing. Set \(W_1=1\). Winding
the \(j\)th strand once around the preceding strands gives
\[
 J_j=W_jW_{j-1}^{-1}=
 \sigma_{j-1}\cdots\sigma_2\sigma_1^2\sigma_2\cdots\sigma_{j-1}.
\]
Indeed one obtains \(W_j\) by adding this winding to the full twist
of the first \(j-1\) strands. Since
\(J_{j+1}=\sigma_j J_j\sigma_j\) and \(W_{j-1}\) commutes with
\(\sigma_j\), centrality of \(W_j\) in \(B_j\) gives
\begin{equation}\label{eq:relation}
 (\sigma_j W_j)^2=J_{j+1}W_{j-1}W_j=W_{j-1}W_{j+1}.
\end{equation}
For \(j=3\), the charges of the first two and the first four strands
on \(\Pi\) are both \(2\). The latter equals the charge of the last
pair by the vacuum condition. Hence \(\tW_2=I\) and
\(\tW_4=q^{-8}I\) there by \eqref{eq:full}. It follows that
\(A=D(\lambda)M(\mu)\) satisfies
\[
                A^2=q^{-8}I,\qquad \det A=\lambda\mu=-q^{-8}.
\]
Cayley--Hamilton gives \(\tr A=0\).

Since both projections have rank one,
\begin{equation}\label{eq:symmetry}
 \tr(D(x)M(y))=x+y+(x-1)(y-1)\tr(PQ).
\end{equation}
This is symmetric in \(x,y\), which proves the second vanishing.
Solving at \((\lambda,\mu)\) gives
\[
 \tr(PQ)=\frac{-(\lambda+\mu)}{(\lambda-1)(\mu-1)}
      =\frac{1}{1-\lambda-\lambda^{-1}}=\frac{1}{d_a^2-1}.
\]
This number lies strictly between zero and one. Thus \(P\) has
nonzero off-diagonal entries in the basis \((\ket{11},\ell)\).
Applying Cayley--Hamilton to
\(D(x)M(y)\) and multiplying on the right by \(M(y)^{-1}\) yields
\[
 D(x)M(y)D(x)=\tr(D(x)M(y))D(x)-xyM(y)^{-1}.
\]
The second term is diagonal. The first has a nonzero off-diagonal
entry unless \(x=1\) or the trace vanishes. This proves the
criterion and \eqref{eq:cancel}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:family}]
For arbitrary integers \(r,h\), set \(x=\lambda^r\) and \(y=\mu^h\).
Suppose first that \(\tr(D(x)M(y))=0\). On the three logical
lines outside \(\Pi\), the normalized action of
\(\sigma_3^r W_3^h\sigma_3^r\) has eigenvalues \(yx^2,y,y\).
Together with \eqref{eq:cancel} this gives
\[
                       \diag(yx^2,y,y,-x,-xy).
\]
The outer crossings in \eqref{eq:family} contribute \(x^{-2}\)
for each outer pair of label \(0\). Thus the normalized matrix of
\(G_{r,h}\) is
\begin{equation}\label{eq:phase}
           yx^{-2}\diag(1,1,1,-x^3/y,-x^3).
\end{equation}
This is the step at which the order of the phases matters.
For \((x,y)=(\lambda,\mu)\) the controlled phase is \(1\).
For \((x,y)=(\mu,\lambda)\) it is
\(-\mu^3/\lambda=\lambda^8\).

It remains to realize the interchange by integral powers.
As \(4\mid L\), the integer \(L/2-1\) is coprime to \(L\), so
\(\lambda=\exp(2\pi i(L/2-1)/L)\) has order \(L\). In particular
\(\lambda^{L/2}=-1\) and \(\mu=\lambda^{L/2+3}\).
The residue \(r\) in the theorem is odd and \(2r\equiv6\pmod L\).
Since \(3\nmid L\), we have \(\gcd(r,L)=1\). Taking \(h\)
inverse to \(r\) modulo \(L\) gives \(\lambda^r=\mu\) and
\(\mu^h=\lambda\). The two middle powers induce the same
transposition, and the other factors are pure.

Since \(L>8\), we have \(\lambda^8=e^{-16\pi i/L}\ne1\).
On the product of two normalized equal superpositions the output
coefficient matrix has determinant \((\lambda^8-1)/4\) up to phase.
For \(16\mid L\) we have \((\lambda^8)^{L/16}=-1\).
\end{proof}

\subsection*{The ribbon phase at level fourteen}
For \(L=16\) take \(r=-5\), \(h=3\). Then \(\lambda^8=-1\).
Replace the factor \(\sigma_1^{10}\) in \(G_{-5,3}\) by
\(\sigma_1^{-6}\). This leaves the normalized
matrix unchanged and multiplies the ribbon matrix by
\(R_2^{-16}=-i\). The factors in \(W_3=W_2J_3\) commute.
Since \(\sigma_1\) commutes with \(\sigma_3\), cancellation gives
\[
 \sigma_5^{10}\sigma_3^{-5}J_3^3\sigma_3^{-5}=\Gamma,
 \qquad J_3=\sigma_2\sigma_1^2\sigma_2.
\]
The word has \(32\) crossings and exponent sum \(12\). In
\eqref{eq:phase} we have \(\lambda\mu^{-2}=q^{-6}\) and
\(-\mu^3=q^{-2}\). Restoring \(R_2^{12}=q^6\) gives
\eqref{eq:physical}, including the common phase. Mirroring
\(\Gamma\) gives \(\Gamma^{-1}\) since the word after the commuting
factor \(\sigma_5^{10}\) is palindromic. This conjugates the last
entry and fixes the gate on \(C\).

\begin{remark}
The braid \(\sigma_3 J_3\sigma_3\) occurs in
\cite[Lemma~3.2]{Cui}. The exact sign at levels \(k=8m-2\) in
\cite[Fig.~3 and p.~160501-4]{HBS} occurs in one step of a construction involving
an approximate exchange and its inverse. Here the whole gate is
exact. The four-strand obstruction of \cite[\S VII, Fig.~20]{HZBS} concerns
two strands from each block and independence of the surrounding
fusion state. The first four strands in \eqref{eq:Gamma} comprise
three from the first block and one from the second. Their total label
equals that of the last pair, hence is \(0\) or \(2\). This excludes
the spin-two channel (label \(4\)) used in that obstruction.
\end{remark}

\section{Density with exact preservation of the code}\label{sec:dense}

Assume the hypotheses of Theorem~\ref{thm:family}. We pass from
one qubit to two using \eqref{eq:family}, then from the code to the
ambient space using a single middle crossing.

\begin{lemma}\label{lem:local}
The closure of the normalized three-strand image on \(V\) contains
\(\SU(V)\). The braid \(\sigma_1\sigma_2^{-1}\) has infinite
projective order on \(V\).
\end{lemma}

\begin{proof}
On \(V\) the adjacent vacuum projections \(P_1,P_2\) have rank one.
For \(j=2\), \eqref{eq:relation} gives
\((T_2\tW_2)^2=\mu I\), while
\(\det(T_2\tW_2)=\lambda^3=-\mu\). Thus \(T_2\tW_2\) has trace
zero. Since \(\tW_2=T_1^2=I+(\lambda^2-1)P_1\), the same rank-one
calculation as in \eqref{eq:symmetry} gives
\[
 s=\tr(P_1P_2)=\frac{-(\lambda+\lambda^2)}
 {(\lambda-1)(\lambda^2-1)}
 =\frac1{2-\lambda-\lambda^{-1}}=d_a^{-2}.
\]
Now \(U=T_1T_2^{-1}\) has determinant one and
\[
 \tr U=\lambda+\lambda^{-1}
       +(\lambda-1)(\lambda^{-1}-1)s=1+\lambda+\lambda^{-1}.
\]
Finite projective order would imply \(U^m=\pm I\) for some \(m>0\).
Its eigenvalues would be roots of unity, so every algebraic conjugate
of their sum would have modulus at most two. Since \(\lambda\) is a
primitive \(L\)th root, a cyclotomic automorphism sends \(\tr U\)
to \(1+2\cos(2\pi/L)>2\). This proves infinitude.

The image closure is an infinite compact Lie group with finite
determinant image. Its Lie algebra is a nonzero subalgebra of
\(\su(2)\). Any proper one is a line, since the Lie bracket on
\(\su(2)\simeq\mathbb R^3\) is a multiple of the cross product. If this line were spanned by \(Y\), conjugation by
each \(T_i\) would send \(Y\) to \(Y\) or \(-Y\). The second choice
exchanges the eigenlines of \(Y\) and forces \(\tr T_i=0\), whereas
\(\tr T_i=1+\lambda\ne0\). The first choice for both generators
would make them simultaneously diagonal, contrary to \(0<s<1\).
Thus the Lie algebra is \(\su(2)\).
\end{proof}

\begin{proposition}\label{prop:dense}
The closure of the normalized image of \(\Stab(C)\) on \(H\) contains
\(\SU(C)\oplus 1\). The closure of the normalized image of \(B_6\)
contains \(\SU(H)\). Both inclusions hold for pure braids as well.
\end{proposition}

\begin{proof}
A normalized local generator fixes \(\ell\) since a triple of label
\(3\) has no adjacent vacuum pair. By Lemma~\ref{lem:local}, the
closure of the stabilizer image therefore contains
\((\SU(V)\otimes\SU(V))\oplus 1\). Let \(K\) and \(G\) be the two closures in the proposition.
Their complexified Lie algebras are invariant under conjugation by
\(K\) and \(G\), respectively. We first work in the complexified
Lie algebra of \(K\), using matrix units \(E_{ij}\) in the ordered basis of
Theorem~\ref{thm:CZ}. The two local algebras give
\[
                E_{13}+E_{24},\qquad E_{12}+E_{34}
\]
and their transposes. Put \(\zeta=\lambda^8\). Conjugation by the
matrix in \eqref{eq:phase} for the interchanged phases gives
\[
                E_{13}+\zeta^{-1}E_{24},\qquad
                E_{12}+\zeta^{-1}E_{34}.
\]
Since \(\zeta\ne1\), we obtain each matrix unit separately and likewise
its transpose. The corresponding edges connect all four basis states.
The identities
\[
 [E_{ij},E_{jk}]=E_{ik}\quad(i\ne k),\qquad
 [E_{ij},E_{ji}]=E_{ii}-E_{jj}\quad(i\ne j)
\]
then give \(\sli_4(\C)\oplus 0\).

Now work in the complexified Lie algebra of \(G\). The element
\(T_3\) of \(G\) multiplies \(\ket{00}\) by \(\lambda\)
and sends \(\ket{11}\) to \(\alpha\ket{11}+\beta\ell\), with
\(\beta\ne0\) by Lemma~\ref{lem:trace}. Its conjugate of \(E_{14}\)
is \(\lambda(\overline\alpha E_{14}+\overline\beta E_{15})\).
Subtracting a multiple of \(E_{14}\) gives \(E_{15}\) up to scalar,
and similarly we obtain \(E_{51}\). The same commutators now yield
\(\sli_5(\C)\).

In both calculations the real Lie algebra is the skew-Hermitian part
of its complexification. Exponentiating gives the asserted special
unitary subgroups. Intersecting either group with the pure braid group
\(\PB_6=\ker\pi\) gives a subgroup of finite index. The two image closures
have finite index in \(K\) and \(G\), respectively, hence contain
the corresponding identity components. The same argument
applies to \(\PB_3\) in Lemma~\ref{lem:local}.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:CZ}]
Equation~\eqref{eq:physical} was proved in Section~\ref{sec:twist}.
The density statements follow by projectivizing Lemma~\ref{lem:local}
and Proposition~\ref{prop:dense}. It remains to check the assertion
about the category.

The fundamental object generates by \eqref{eq:data}. In fact,
every nontrivial fusion subcategory contains label \(k\).
If it contains a label \(0<j<k\), then it contains \(2\).
Indeed \(j\) occurs twice in \(a^{\otimes2}\otimes j\), so it
occurs once in \(2\otimes j\). By rigidity and self-duality,
\(2\) occurs in \(j\otimes j\). For \(2\le i\le k-2\), the same
fusion rule puts \(i+2\) in \(2\otimes i\). Since \(k\) is even
this reaches \(k\). Two nontrivial Deligne factors would intersect
only in the subcategory generated by the unit, a contradiction.
\end{proof}

\subsection*{Registers of arbitrary size}
For the single-qubit gates we need just two braids. Put
\(x=\sigma_1\), \(y=\sigma_2\) in \(B_3\). The identities
\(W_3=x^2yx^2y=y^2xy^2x\) show that
\(N=\langle x^2,y^2,W_3\rangle\) is normal. For example,
\(xy^2x^{-1}=y^{-2}W_3x^{-2}\), and \(x^2\in N\) also gives
invariance under conjugation by \(x^{-1}\). The quotient is
\(S_3\) by the Coxeter presentation, since \(N\) consists of pure
braids. Hence \(N=\PB_3\). As \(W_3\) is scalar on \(V\), the two
squares alone generate a projectively dense subgroup on \(V\).

The six-strand gate uses the vacuum condition. In a larger register
two selected triples need not have combined vacuum charge.
We keep that condition on six \emph{bundles} instead.

For \(m\ge1\), use the left-associated fusion paths of \(2m+2\)
fundamental anyons with total vacuum charge. Let \(u_i\) be the
label after the first \(i\) strands. Take the code \(C_m\) with
\begin{equation}\label{eq:path}
 u_{2j+1}=1\quad(0\le j\le m),\qquad
 u_{2j}=2b_j\quad(1\le j\le m),\qquad b_j\in\{0,1\}.
\end{equation}
Here \(u_0=u_{2m+2}=0\). By the fusion rule, the \(m\) bits are
independent. We use the dense encoding of Xu and Taylor
\cite[Fig.~1(d) and \S II]{XT} in a fusion-path basis, as in
Wang's Ising and Fibonacci examples \cite[pp.~91--93]{Wang}.
A change from the pair charges in \cite{XT} to the prefix labels
in \eqref{eq:path} is a local change of basis on each qubit, since
the two flanking odd labels are fixed.

\begin{corollary}\label{cor:register}
At every level of Theorem~\ref{thm:family}, the pure braid
stabilizer of \(C_m\) has dense projective image in \(\PU(2^m)\).
It suffices to use \(3m-1\) pure braids, two on each qubit and one
controlled phase on each neighboring pair. At level fourteen the
latter braid has \(20m-8i\) crossings for the pair \(i,i+1\).
It implements controlled-\(Z\) on that pair and acts as the
identity on all other qubits.
\end{corollary}

\begin{proof}
Fix isometries \(t\colon\one\to a^{\otimes2}\) and
\(f_b\colon a\to a^{\otimes3}\) with first pair of label \(2b\)
for \(b=0,1\). For a bit string \(w\) define
\[
 F_\varnothing=\mathrm{id}_a,\qquad
 F_{wb}=(F_w\otimes I_2)f_b,\qquad e_w=(F_w\otimes I_1)t,
 \qquad I_j=\mathrm{id}_{a^{\otimes j}}.
\]
The \(e_w\) with \(|w|=m\) form an orthonormal basis of \(C_m\)
since they are isometries with the distinct paths \eqref{eq:path}.
For any string \(v\) there is a unique
\(S_v\colon a\to a^{\otimes(2|v|+1)}\) with
\(e_v=(I_1\otimes S_v)t\), by self-duality and rigidity. In fact
\(S_v^*S_{v'}=\delta_{vv'}I_1\) for strings of equal length, as
one sees by pairing this scalar endomorphism with \(t\).
The recursion gives \(F_{wv}=(F_w\otimes I_{2|v|})F_v\) and hence
\(e_{wv}=(F_w\otimes S_v)t\). In particular,
\begin{equation}\label{eq:bundle}
 e_{ubcv}=(F_u\otimes I_4\otimes S_v)e_{bc},
 \qquad e_{bc}=(f_b\otimes S_c)t .
\end{equation}
On six strands the fourth prefix and the last pair have equal
charges by vacuum duality. Hence \(e_{bc}\) spans the logical
line \(\C\ket{bc}\) of Theorem~\ref{thm:CZ} and \(C_2=C\).

Put \(|u|=i-1\), \(|v|=m-i-1\). Replace the strands of any pure
six-strand braid \(\beta\) by parallel bundles of respective widths
\[
                  (2i-1,1,1,1,1,2m-2i-1)
\]
without internal twists. Denote the resulting braid by \(\beta_i\).
In the ribbon representation, naturality gives
\[
 \rho(\beta_i)(F_u\otimes I_4\otimes S_v)
       =(F_u\otimes I_4\otimes S_v)\rho(\beta),
\]
where \(\rho\) denotes the corresponding braid action on tensor
powers. In fact the hexagon axiom expands each bundle crossing
into ordinary crossings. Naturality moves the two maps through
these crossings, and purity returns the bundles to their original
positions with their internal order unchanged.

By \eqref{eq:bundle}, if \(\beta\) preserves \(C\) and has matrix
\(M\) there in the \(e_{bc}\) basis, then
\[
 \rho(\beta_i)e_{ubcv}=\sum_{b',c'}M_{b'c',bc}\,e_{ub'c'v}.
\]
For \(\Gamma\) the phases of the basis vectors cancel because
\eqref{eq:physical} is diagonal. Thus \(\Gamma_i\) sends
\(e_{ubcv}\) to \((-1)^{bc}e_{ubcv}\). In \eqref{eq:Gamma} the first strand
meets six crossings and the last meets ten. They do not cross one
another. The expanded word therefore has length
\[
           6(2i-1)+10(2m-2i-1)+16=20m-8i.
\]

For a single bit \(i\), take \(|u|=i-1\), \(|v|=m-i\).
The identity \(e_{ubv}=(F_u\otimes I_2\otimes S_v)e_b\)
gives the analogous construction for each of \(\sigma_1^2,\sigma_2^2\).
Cable the first three strands with widths \((2i-1,1,1)\) and leave
the remaining strands idle. These two braids act on bit \(i\)
alone, with dense projective image.

For \(m\ge2\), add one cable of \(G_{r,h}\) on each adjacent
pair, using \(\Gamma\) at level fourteen. The matrix-unit argument
in Proposition~\ref{prop:dense} uses only the local groups and this
controlled phase. Thus the projective closure contains all
two-qubit gates on neighboring pairs, hence on all pairs by swaps.
It contains the one-parameter group \(\exp(itZ)\) on any bit,
where \(Z=\diag(1,-1)\).
Conjugating by controlled-NOT gates with this bit as target replaces
\(Z\) by a product of \(Z\)'s on any set containing the target.
Local changes of basis therefore give \(\exp(itP)\) for every
nonidentity Pauli string \(P\). The matrices \(iP\) span \(\su(2^m)\),
so the closure is the full projective group.
\end{proof}

\subsection*{An infinite cyclic subgroup}
Powers of \(\Gamma\) alone give just two logical gates.
A local factor changes this behavior.

\begin{corollary}\label{cor:powers}
At level fourteen let
\[
                   \Omega=\Gamma(\sigma_4\sigma_5^{-1})^3 .
\]
Every nonidentity element of the infinite cyclic group
\(\langle\Omega\rangle\) is a pure leakage-free entangling braid.
One product input witnesses entanglement for all these elements.
\end{corollary}

\begin{proof}
The local factor is pure because the permutation of
\(\sigma_4\sigma_5^{-1}\) is a three-cycle. On the right qubit the
factor acts by \(T=(T_4T_5^{-1})^3\), which has infinite projective
order by Lemma~\ref{lem:local}.
In the basis for the outer pair, \(T_5\) is diagonal and \(T_4\)
is not, since the two projections have overlap \(s\in(0,1)\).
Every nonzero power of \(T_4T_5^{-1}\) on this qubit has distinct
eigenvalues and the same eigenlines. In particular \(T^m\) is
nondiagonal for \(m\ne0\).

Fix \(m\ne0\) and put \(Z=\diag(1,-1)\). On \(C\) the two control
blocks of \(\Omega^m\) are \(T^m\) and \((ZT)^m\). If they were proportional, \(T^m\)
would commute with \(ZT\) and hence with \(Z\), a contradiction.
For each \(m\ne0\), the nonscalar operator \(T^{-m}(ZT)^m\) has
at most two eigenlines in \(V\). Choose a unit vector \(v\) outside
the countable union of these eigenlines. The two target vectors \(T^mv\) and
\((ZT)^mv\) are then independent, so the input
\(2^{-1/2}(\ket0+\ket1)\otimes v\) has entangled output for all \(m\ne0\).
\end{proof}

\section{The same stabilizer with two different actions}
\label{sec:double}

We now prove Theorem~\ref{thm:double}. Forgetting the grading
identifies both generated fusion subcategories with \(\Rep(S_3)\).
Their braidings differ.

\subsection*{Two gradings of the standard representation}
Write
\[
 S_3=\langle r,s\mid r^3=s^2=1,\ srs=r^{-1}\rangle,
 \qquad \omega=e^{2\pi i/3}.
\]
We realize \(\cD\) as \(S_3\)-graded Hilbert spaces with unitary
\(S_3\)-action carrying degree \(g\) to degree \(hgh^{-1}\) under
\(h\). Morphisms are degree-preserving intertwiners, degrees multiply
under tensor product, and the braiding sends
\(v_g\otimes w\) to \(gw\otimes v_g\) for \(v_g\) of degree \(g\).
See \cite[\S3, (3.1)]{Kir} and \cite[\S2.1]{CHW}. Quantum dimensions are
ordinary dimensions.

For \(\delta=0,1\) let \(A_\delta\) have orthonormal basis \(e_p\)
for \(p=\pm1\), with
\[
 r e_p=\omega^p e_p,\qquad se_p=e_{-p},\qquad
 \deg(e_p)=r^{\delta p}.
\]
The underlying representation is irreducible. Put \(E=A_0\) and
\(X=A_1\), denoted by \(C\) and \(G\) in
\cite[Tables~1--2]{CHW}. Let \(\eps\) be the sign representation in
identity degree. For either \(A=A_\delta\) we have
\begin{equation}\label{eq:fusionS}
 A^{\otimes2}\simeq\one\oplus\eps\oplus A,\qquad
 \eps^{\otimes2}\simeq\one,\qquad \eps\otimes A\simeq A.
\end{equation}
In ket notation for sign words, the inclusions of the first two
summands are given by the vectors
\[
 w_\pm=2^{-1/2}(\ket{+,-}\pm\ket{-,+}),
\]
and the third by \(J(e_p)=\ket{-p,-p}\), since
\(-2p\equiv p\bmod 3\). In particular, both objects are self-dual.
On all tensor powers of \(A\), degree is determined by the
\(r\)-eigenvalue. Every ordinary intertwiner therefore preserves
degree. The forgetful functor on the fusion subcategory generated by
either object gives a tensor equivalence with \(\Rep(S_3)\).

The braiding is
\begin{equation}\label{eq:exchange}
 c_{A,A}(e_p\otimes e_q)=\omega^{\delta pq}e_q\otimes e_p .
\end{equation}
Thus each braid acts on the tensor power by a permutation of the
words followed by phases in \(\{1,\omega,\omega^2\}\). In particular
\(F(E)\) and \(F(X)\) hold. The general finiteness theorem for
twisted doubles is due to Etingof, Rowell and Witherspoon
\cite[Theorem~4.2]{ERW}.

Cui, Hong and Wang~\cite[\S\S B.1.1 and B.3.1]{CHW} give the braid matrices on
four particles of type \(C\) or \(G\) with vacuum charge.
Byles, Forbes and Pachos \cite[\S2.2]{BFP} compare the double
exchanges on a single qutrit, with conjugate phases for \(G\).
Here we compare the actions across two blocks.

For a sign word \(x\) let \(-x\) denote its simultaneous negation.
Set
\[
 \cW_n(j)=\{x\in\{1,-1\}^n:\textstyle\sum_i x_i=j\text{ in }\F_3\}.
\]
An orthonormal basis for \(V_A^A(n)\) is given by
\begin{equation}\label{eq:words}
 f_x(e_+)=\ket{x},\qquad f_x(e_-)=\ket{-x},
 \qquad x\in\cW_n(1).
\end{equation}
Indeed \(e_+\) can map to any weight-one vector and the reflection
\(s\) determines the other image. For block charges \(\one,\eps\)
the corresponding bases consist of normalized sums and differences
of \(\ket{x},\ket{-x}\) for weight-zero words, one per opposite pair.
For \(n\ge3\) we can prescribe the sign at any one position and
realize any desired weight, since two free signs give all residues.

\begin{lemma}\label{lem:perm}
For \(n\ge3\), either choice \(a=A_\delta\) and every admissible
\(b,c\), the permutation image of the code stabilizer is \(K_n\).
The stabilizer itself is \(\pi^{-1}(K_n)\) if \(\delta=0\) or if
\(b=A_\delta\).
\end{lemma}

\begin{proof}
All within-block braids act locally. Exchanging the two whole blocks
by braiding interchanges their multiplicity spaces and applies
\(c_{b,b}\) to \(t\), by naturality. Since \(\Hom(c,b\otimes b)\)
is a line by \eqref{eq:fusionS}, this gives swap up to a scalar.
Thus the permutation image contains \(K_n\). Any subgroup strictly
containing \(K_n\) contains a permutation taking one block to a
set meeting both. Conjugating a suitable transposition in the
original block gives a transposition across the cut. Further conjugation
by within-block permutations gives the middle transposition
\((n,n+1)\).

We show that no lift of this transposition preserves the code. Each
lift permutes sign words with nonzero coefficients by
\eqref{eq:exchange}. It therefore suffices to exhibit a word that
acquires a forbidden left weight. Distinct terms cannot cancel.

\smallskip
\noindent\emph{Block charge \(\one\) or \(\eps\).}
Here \(c=\one\), and both halves of every word in the code have weight
zero. Choose weight-zero \(x,y\) with \(x_n=-1,\ y_1=1\).
The product of the corresponding sums or differences contains
\(\ket{x,y}\). Its left weight changes from \(0\) to \(2\).

\smallskip
\noindent\emph{Block charge \(A_\delta\).}
Every left half now has nonzero weight. Choose \(x\in\cW_n(1)\)
with \(x_n=-1\). For \(c=\one,\eps\) take \(y\in\cW_n(1)\)
with \(y_1=-1\). Then \((f_x\otimes f_y)w_\pm\) contains
\(\ket{x,-y}\). For \(c=A_\delta\) take \(y_1=1\) instead and
evaluate \((f_x\otimes f_y)J\) at \(e_-\) to obtain \(\ket{x,y}\).
In either case the left weight changes from \(1\) to \(0\) modulo
three. This proves the claim about the permutation image.

\smallskip
For \(\delta=0\) the action factors through \(\pi\). For \(b=A_\delta\)
each coupled basis map is supported on a word and its simultaneous
negation, considering both input basis vectors when \(c=A_\delta\).
Every pure braid is diagonal in the word basis. Its phase is unchanged
by simultaneous negation since every crossing contributes a product
of two signs to the exponent. Thus the pure braid group is contained
in the stabilizer in both cases, proving the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:double}]
For \(n=2\), all local dimensions are at most one by
\eqref{eq:fusionS}. For \(n\ge3\) Lemma~\ref{lem:perm} identifies
the stabilizer for \(E\). Since pure braids act trivially, the gate
is a tensor product of the local unitaries induced by within-block
permutations, possibly followed by a scalar multiple of the swap. The scalar is \(-1\) for \(b=E,\ c=\eps\) by the
antisymmetry of \(w_-\), and \(1\) otherwise. It can be absorbed
into either local unitary.

For \(a=b=X\) and \(c=\one\) the same lemma applies. The coupled
basis is
\[
 (f_x\otimes f_y)w_+=2^{-1/2}(\ket{x,-y}+\ket{-x,y}).
\]
The square of the middle crossing contributes the same phase on
both terms. Since \({-2\equiv1\bmod3}\), its logical action is
\begin{equation}\label{eq:boundary}
 f_x\otimes f_y\longmapsto\omega^{x_n y_1} f_x\otimes f_y.
\end{equation}
Choose one basis vector of each final sign in the first block and of
each initial sign in the second. For the product of the corresponding
normalized equal superpositions, the output coefficient matrix has
the following submatrix in the chosen rows and columns.
\begin{equation}\label{eq:minor}
 M=\frac12\begin{pmatrix}\omega&\omega^{-1}\\\omega^{-1}&\omega\end{pmatrix},
 \qquad \det M=\frac{\omega^2-\omega}{4}\ne0.
\end{equation}
This proves entanglement. Only the test input uses a pair of
two-dimensional subspaces. Formula~\eqref{eq:boundary} holds on
the full code.
\end{proof}

\subsection*{Which pure braids entangle?}
In the case \(a=b=X,\ c=\one\), equation~\eqref{eq:boundary}
extends to a criterion for all pure braids. Put
\[
 H_n=\{v\in\F_3^n:\textstyle\sum_i v_i=0\}.
\]
For a pure braid \(\beta\), let \(L_{ij}(\beta)\in\F_3\) be the linking
number of strands \(i,n+j\) reduced modulo three, namely half their
signed crossing count. Denote the resulting matrix by \(L(\beta)\). Let \(\mathcal G\)
be the pure braid image on the code and \(\mathcal D_{\mathrm{loc}}\)
the group of all products of local diagonal unitaries in the bases
\eqref{eq:words}.

\begin{proposition}\label{prop:link}
For \(n\ge3\), a pure braid \(\beta\) entangles this code precisely when
the bilinear form \(x^{\mathsf T} L(\beta)y\) restricts nontrivially
to \(H_n\times H_n\). Restriction to \(H_n\times H_n\) induces a group isomorphism
\[
 \mathcal G/(\mathcal G\cap\mathcal D_{\mathrm{loc}})
 \simeq \Bil(H_n,H_n)\simeq\F_3^{(n-1)^2}.
\]
\end{proposition}

\begin{proof}
Crossings between two strands from the same block contribute a
phase depending on that block alone. Summing the other contributions
from \eqref{eq:exchange} gives \(-2x^{\mathsf T}L(\beta)y\), so
up to local diagonal gates the entries are
\[
                  \omega^{x^{\mathsf T}L(\beta)y},
       \qquad x,y\in\cW_n(1).
\]
This phase table factors as a row phase times a column phase if and
only if all its two-by-two minors vanish. A nonzero minor gives an
entangled output as in \eqref{eq:minor}. Thus the gate fails to
entangle precisely when
\[
          (x-x')^{\mathsf T}L(\beta)(y-y')=0
       \quad \text{for all }x,x',y,y'\in\cW_n(1).
\]
The differences span \(H_n\). Indeed, put opposite signs at two
specified positions and choose the other signs to sum to \(1\)
modulo three. Interchanging the two signs gives a nonzero multiple
of the difference of the corresponding coordinate vectors.

Linking numbers add under composition. Every matrix occurs, since a
conjugate of a squared crossing winds any chosen pair once with
all other linking numbers zero. Every bilinear form on \(H_n\)
extends to \(\F_3^n\). This proves the group assertion as well.
\end{proof}

For \(n=3\), let \(\ket{i}\) be the vector \(f_x\) whose minus
sign occurs in position \(i+1\), for \(i=0,1,2\). Then
\(u=(0,1,-1)^{\mathsf T}\) satisfies \(u^{\mathsf T}x=i\)
in \(\F_3\). Let \(A_{st}\) wind strand \(t\) once positively around
\(s\) with all other linking numbers zero. We obtain the exact
two-qutrit gate
\[
 A_{25} A_{26}^{-1} A_{35}^{-1} A_{36}\colon
 \ket{i,j}\longmapsto\omega^{ij}\ket{i,j}.
\]
Indeed \(L=uu^{\mathsf T}\) and the within-block linking numbers vanish.

Each qutrit uses the full multiplicity space of three particles
of type \(G\) in the notation of \cite{CHW}. The encodings of \cite[\S2.3, Fig.~1]{CHW}
select three-dimensional subspaces of a nine-dimensional block
of four particles of type \(D\). For another exact qutrit gate,
in \(\SU(2)_4\), see
\cite[\S III.B, Fig.~2]{CW}.

\subsection*{Primeness of the double}
A modular category is prime if it admits no braided Deligne
decomposition into two nontrivial factors. For \(\cD\) we can rule out
a decomposition even after forgetting its braiding.

There are eight simple objects in \(\cD\), all of integral dimension.
The only invertibles are \(\one,\eps\). The centralizers of
the class representatives \(1,s,r\) in \(S_3\) have \(3,2,3\)
irreducible representations, respectively. Each simple object has
dimension equal to the dimension of the corresponding representation
times the size of its conjugacy class \cite[Table~1]{CHW}. A nontrivial decomposition
would have a rank-two factor. Its nonunit simple is self-dual, so
its dimension \(d'\) satisfies \((d')^2=1+md'\) for an integer
\(m\ge0\). Integrality gives \(d'=1\), so this factor would consist of
\(\one,\eps\). Tensoring by \(\eps\) would then act without fixed
points on simple objects of the product. But
\(\eps\otimes E\simeq E\) by \eqref{eq:fusionS}. This proves the
claim and completes Corollary~\ref{cor:both}.

\section{Entangling phases in products}\label{sec:products}

The crossing in \eqref{eq:boundary} gives a second way to see why
neither criterion is necessary. We first arrange for the
same braid to entangle two codes whose stabilizers have finite
and infinite projective images, respectively.
The level-fourteen example has a tensor generator and dense local
image. Here the useful feature is that the gate works for every
block length \(n\ge3\).

\subsection*{A Fibonacci factor}
Let \(\cF\) be the unitary Fibonacci category with nontrivial
simple \(\tau\), so that \(\tau^{\otimes2}\simeq\one\oplus\tau\)
and \(d_\tau=\varphi=(1+\sqrt5)/2\). The two exchange eigenvalues
are \(e^{-4\pi i/5}\) and \(e^{3\pi i/5}\)
\cite[\S2.1]{Cui}. Both have tenth power one. Write
\(U_n=\Hom(\tau,\tau^{\otimes n})\).

\begin{proposition}\label{prop:product}
In \(\cD\boxtimes\cF\) put \(A=X\boxtimes\tau\). For every \(n\ge3\)
the pure braid \(\sigma_n^{10}\) entangles the two full blocks
without leakage both for \(a=b=X\boxtimes\one\) and for \(a=b=A\),
with vacuum total charge. One has \(d_A^2=6+2\sqrt5\).
The two stabilizers have finite and infinite projective images on
the respective codes.
\end{proposition}

\begin{proof}
In a Deligne product the two braidings act componentwise. For \(A\)
the local space is \(V_X^X(n)\otimes U_n\). The unique vacuum
coupling factors into the two vacuum couplings. Regrouping tensor
factors by category identifies the code inclusion with the tensor
product of the two inclusions. Since the tenth power of the middle
crossing is the identity on the entire Fibonacci space, the gate,
written back in block order, is
\begin{equation}\label{eq:product}
 (f_x\otimes u)\otimes(f_y\otimes v)\longmapsto
 \omega^{-x_n y_1}(f_x\otimes u)\otimes(f_y\otimes v).
\end{equation}
Indeed, the fifth power of the phase in \eqref{eq:boundary}
conjugates it. Fixing any unit vectors \(u,v\in U_n\) gives the
complex conjugate of the submatrix in \eqref{eq:minor}. Omitting \(u,v\) proves the
claim for \(X\boxtimes\one\). The dimension formula follows from
\(d_A=2\varphi\).

For infinitude, consider \(\beta=\sigma_1\sigma_2^{-1}\).
On \(U_3\) divide both generators by \(e^{3\pi i/5}\).
In the basis of \cite[\S\S2.1--2.2]{Cui} the normalized
generators are \(R\) and \(FRF\), where
\[
 R=\diag(e^{3\pi i/5},1),\qquad
 F=\begin{pmatrix}t&\sqrt t\\\sqrt t&-t\end{pmatrix},
 \qquad t=\varphi^{-1}.
\]
The matrix \(RFR^{-1}F\) has determinant one and trace
\(2t^2+2t\cos(3\pi/5)=t^2=(3-\sqrt5)/2\). The conjugate
\((3+\sqrt5)/2>2\) gives infinite projective order as in
Lemma~\ref{lem:local}.

On \(X^{\otimes3}\) the action of \(\beta\) sends
\(\ket{i,j,k}\) to \(\omega^{k(i-j)}\ket{k,i,j}\).
The three cyclic exponents sum to zero. Hence \(\beta^3\) acts
trivially on this factor and has infinite projective order on
\(V_A^A(3)\).

For \(n\ge3\), choose an isometry \(g\colon A\to A^{\otimes(n-2)}\),
which exists by the two fusion rules. Then
\(f\mapsto(f\otimes\mathrm{id}_{A^{\otimes(n-3)}})g\) embeds
\(V_A^A(3)\) isometrically into \(V_A^A(n)\) and intertwines
the first three strands. Acting in the left block alone therefore
gives an infinite projective image on the code. Finiteness for
\(X\boxtimes\one\) follows from Theorem~\ref{thm:double}.
\end{proof}

In this same product, \(E\boxtimes\one\) has exactly the codes and
braid actions of \(E\), since its Fibonacci component stays trivial.
Thus all four implications already fail in a single category.
Appendix~\ref{sec:prime} gives such an example in a prime category.

At \(n=3\) the local dimension for \(A\) is \(3\cdot2=6\).
The \(22\) sign words of length six and weight zero pair under
negation, giving \(11\) vacuum maps for \(X\). The Fibonacci fusion
rule gives five for \(\tau\). Thus \eqref{eq:product} preserves
a \(36\)-dimensional code in a \(55\)-dimensional space. All the
entanglement in this example comes from the \(X\) factor.
Both codes in Proposition~\ref{prop:product} are proper for all
\(n\ge3\), since each block power
also contains the vacuum by the fusion rules.

\subsection*{An arbitrary second factor}
The exponent ten in Proposition~\ref{prop:product} reflects the
order of the Fibonacci exchange. A suitable dihedral group allows
the same argument for any prescribed second factor.

\begin{proposition}\label{prop:dihedral}
Let \(Y\) be simple in a unitary modular category \(\cC\).
For some odd prime \(p\), the product of the double of the dihedral
group of order \(2p\) with \(\cC\) contains a simple object \(A\)
such that
\[
             d_A=2d_Y,\qquad P(A),\qquad
             F(A)\Longleftrightarrow F(Y).
\]
A power of \(\sigma_3\) entangles two triples. If \(Y\) is
self-dual, one can take block charge \(A\) and vacuum total charge.
\end{proposition}

\begin{proof}
Choose \(m>0\) with \(c_{Y,Y}^{2m}=I\). Such an \(m\) exists
by balancing, since on a simple summand \(z\) of \(Y^{\otimes2}\)
the double braiding is \(\theta_z/\theta_Y^2\) and the twists are
roots of unity \cite[Corollary~8.18.2(i)]{EGNO}. Choose an odd prime
\(p\nmid m\) and put \(\xi=e^{2\pi i/p}\). In the double of the
dihedral group of order \(2p\), use the analogue \(X_p\) of \(X\)
with \(r^p=1\) and \(\xi\) replacing \(\omega\). The same two
opposite degrees give a self-dual simple with vacuum coupling
\(w_+\) and braiding \eqref{eq:exchange} with \(\delta=1\).
In \eqref{eq:words} take weights modulo \(p\). The triples of
weight one are exactly the three permutations of \((+,+,-)\).

Put \(A=X_p\boxtimes Y\). Choose simple summands \(B\) of
\(Y^{\otimes3}\) and \(Z\) of \(B^{\otimes2}\), and take block
and total charges \(X_p\boxtimes B\) and \(\one\boxtimes Z\).
Every coupling factors as \(w_+\) times a coupling of \(B,B\)
to \(Z\). For self-dual \(Y\) one can take \(B=Y\), \(Z=\one\).
The word \(\sigma_3^{2m}\) acts as in \eqref{eq:product} with phase
\(\xi^{-2m x_3y_1}\), and the corresponding minor is
\((\xi^{-4m}-\xi^{4m})/4\ne0\) since \(p\nmid8m\). The vacuum
vector \(2^{-1/2}(\ket{+++---}+\ket{---+++})\) for \(X_p\)
lies outside the first factor's code, since \(\pm3\) differ from
\(\pm1\) modulo \(p\). Tensoring it with a nonzero vector of
the other factor's code exhibits properness.

The image on each tensor power of \(X_p\) is finite by
\eqref{eq:exchange}. Hence \(F(Y)\) implies \(F(A)\).
Conversely, if a sector for \(Y\) has infinite image, it still has
infinite image on the finite-index kernel of the braid action on
the corresponding tensor power of \(X_p\). Tensoring with any
nonzero sector of that power proves that \(F(A)\) fails.
\end{proof}

In particular, \(d_Y^2\notin\Z\) implies \(d_A^2\notin\Z\).
Indeed \(d_Y\) is an algebraic integer as an eigenvalue of a fusion
matrix. If \(4d_Y^2\) were integral, \(d_Y^2\) would be a rational
algebraic integer.

\clearpage
\appendix
\section{Both counterexamples in one prime category}\label{sec:prime}

The examples in Corollary~\ref{cor:both} belong to different prime
categories. One can also put the two counterexamples in the same
category without taking a Deligne product of those categories.

\begin{theorem}\label{thm:prime}
There is a unitary modular category \(\cM\) admitting no nontrivial
Deligne decomposition even as a fusion category, with self-dual simple
objects \(E,B\) whose properties are listed below.
\[
\begin{array}{c|ccc}
 & d^2 & \text{all braid images finite} & \text{leakage-free entangler}\\ \hline
 E &4 &\text{yes}&\text{no}\\
 B &14+6\sqrt5 &\text{no}&\text{yes}
\end{array}
\]
For \(a=b=B\), vacuum total charge and every \(n\ge3\), the pure
braid \(\sigma_n^{10}\) is leakage-free and entangling.
\end{theorem}

\subsection*{A center and its neutral component}
Set \(H_0=\Z/3\) and \(G=\langle s\rangle=\Z/2\). Let
\[
 \cK=\VecCat_{H_0}\boxtimes\cF\boxtimes\cF,
\]
where \(\VecCat_{H_0}\) denotes graded Hilbert spaces with the ordinary
associator. Let \(s\) act by inversion of degrees and interchange of
the two Fibonacci factors. Use the canonical tensor identifications
for this action. The unitary crossed product has multiplication
\[
 (U,g)\otimes(V,h)=(U\otimes gV,gh).
\]
The unitary Drinfeld center \(\cM=Z(\cK\rtimes G)\) is modular
\cite[Theorem~6.4]{Mug}.

When a central object crosses an object of degree \(g\), its
summand of degree \(h\) must pass to degree \(g^{-1}hg=h\).
Thus the homogeneous parts inherit half-braidings, and every
simple of \(\cM\) is neutral or odd. The neutral component \(\cM_0\)
is braided equivalent to the equivariantization \(Z(\cK)^G\)~\cite[Theorem~3.5 and \S3D]{GNN}. We use the half-braiding convention
of \cite[Definition~3.4]{Mug}, with arrows reversed relative to
\cite{GNN}. To see the equivalence directly, restrict
the half-braiding of \((U,1)\) to neutral objects to obtain
\(\gamma_V\colon U\otimes V\to V\otimes U\) in \(\cK\).
The half-braiding against \((\one,g)\) is a map
\(a_g=u_g^{-1}\colon U\to gU\). Applying the half-braiding
axiom to two group objects and to the two factorizations of
\((gV,g)\) gives
\[
 a_{gh}=g(a_h)a_g,\qquad
 (\mathrm{id}_{gV}\otimes a_g)\gamma_{gV}
   =g(\gamma_V)(a_g\otimes\mathrm{id}_{gV}).
\]
Thus \(u_{gh}=u_g\,g(u_h)\) and \(u_g\) is a morphism in
\(Z(\cK)\). Conversely these conditions give the half-braiding
against \((V,g)\) by \((\mathrm{id}_V\otimes a_g)\gamma_V\).
Morphisms respect both structures, the \(a_g\) tensor componentwise,
and the braiding on neutral objects is inherited from \(Z(\cK)\).

We use the factorization
\[
 Z(\cK)\simeq Z(\VecCat_{H_0})\boxtimes Z(\cF)\boxtimes Z(\cF).
\]
Componentwise half-braidings give a fully faithful functor
from the right. Testing against objects in one factor imposes
the central intertwining condition on that Hom factor alone.
Imposing all three conditions gives the tensor product of the
three spaces of central morphisms. The dimensions agree by the center dimension formula
\cite[Theorem~1.2]{Mug}. Write the simple labels as
\((j,l;P,Q)\), where \(j,l\in H_0\) give the degree and the
character \(m\mapsto\omega^{lm}\) of the half-braiding. The
involution sends \((j,l;P,Q)\) to \((-j,-l;Q,P)\).
For a label \(D\ne sD\) write \([D]\) for \(D\oplus sD\) with
the two summands interchanged. If \(T\) forgets equivariance,
restriction gives
\[
 \Hom_{\cM_0}([D],Y)\simeq\Hom_{Z(\cK)}(D,TY).
\]
A map \(f\) on \(D\) extends uniquely by \(u_s^Y s(f)\)
on \(sD\). Taking \(Y=[D]\) shows that \([D]\) is simple.

There are two equivariant structures on the unit of \(Z(\cK)\),
given by the trivial and sign characters of \(G\). They yield the
unit and the sign object \(\eps\) of \(\cM_0\).

\begin{lemma}
Every nontrivial fusion subcategory of \(\cM\) contains the sign
object \(\eps\) of \(G\).
\end{lemma}

\begin{proof}
First consider a nonunit simple of \(\cM_0\). If a moved label
\(D\) occurs after forgetting equivariance, then \([D]\) occurs
before forgetting it. Since \(\eps\otimes[D]\simeq[D]\) by changing
the sign on one summand, \(\eps\) occurs in \([D]\otimes[D]^*\).

A fixed label has the form \((0,0;P,P)\). The only invertible in
\(Z(\cF)\) is the unit. Indeed, it must lie over the unit of \(\cF\),
and the scalar \(z\) of a half-braiding on \(\tau\) satisfies
\(z^2=z\) since \(\tau\) occurs in \(\tau^{\otimes2}\).
If \(P\ne\one\), choose a nonunit constituent \(R\) of \(P\otimes P^*\).
After forgetting equivariance, the product of our object with
its dual contains the moved label \((0,0;R,\one)\), so the
previous argument applies. Objects supported only on the unit
of \(Z(\cK)\) form \(\Rep(G)\), with \(\eps\) its only nonunit simple.

Finally let \(Y\) be an odd simple with underlying object
\((M,s)\). Take \(h\in\cK\) of degree \(1\in H_0\) with trivial
Fibonacci labels. The half-braiding against \((h,1)\) gives
\(M\otimes h^{-1}\simeq h\otimes M\), so \(M_{j+1}\simeq M_{j-1}\)
in \(\cF\boxtimes\cF\) for each \(j\in H_0\). All three graded
components are therefore isomorphic. Forgetting the half-braiding
preserves dimension, and \((\one,s)\) is invertible. Hence
\(d_Y=d_{(M,s)}=d_M\ge3\), so \(Y\otimes Y^*\) contains a
nonunit neutral simple.
\end{proof}

In a nontrivial tensor decomposition the two factors would intersect
only in the subcategory generated by the unit. The lemma excludes
such a decomposition.

\begin{proof}[Proof of Theorem~\ref{thm:prime}]
The labels \((0,l;\one,\one)\) give a symmetric subcategory with
ordinary flip. Equivariantizing gives a full copy of \(\Rep(S_3)\).
Here \(r\) acts by \(\omega^l\) on the component indexed by \(l\),
and the involution interchanges opposite weights. The object
\(E=[(0,1;\one,\one)]\) is the standard representation there.
The calculation of Section~\ref{sec:double} applies to every one
of its tensor powers, since the subcategory is full and closed under
taking summands.

Use the canonical braided inclusion \(\cF\subset Z(\cF)\) given by
its braiding. Take
\[
 B_+=(1,1;\tau,\tau),\qquad B_-=(-1,-1;\tau,\tau),\qquad B=[B_+].
\]
Since \(B_+^*=B_-\), the orbit object \(B\) is self-dual and
\(d_B^2=4\varphi^4=14+6\sqrt5\).
Restriction to \(B_+\) gives a unitary identification of braid modules
\[
 V_B^B(n)\simeq\C[\cW_n(1)]\otimes U_n\otimes U_n .
\]
The signs in a target word must sum to one modulo three,
and each Fibonacci component contributes \(U_n\). Restriction
preserves inner products since \(f^*g\) is already scalar on \(B\).
A map specified by \((x,u,v)\) on \(B_+\) is given by
\((-x,v,u)\) on \(B_-\). Thus equivariance imposes no symmetry
condition on \(U_n\otimes U_n\).
On the sign indices the braiding acts by \eqref{eq:exchange}
with \(\delta=1\), since the character of the first label is
evaluated on the degree of the second. On the other two factors
it is the usual Fibonacci braiding. At \(n=3\) the word
\((\sigma_1\sigma_2^{-1})^3\) therefore acts trivially on the signs
and by the tensor square of a unitary of infinite projective
order on the other factors, by the proof of
Proposition~\ref{prop:product}. The
eigenvalue ratios of that unitary recur in its tensor square.

Choose an isometry \(t_+\colon\one\to B_+\otimes B_-\).
The vacuum coupling of \(B,B\) is unique up to phase and equals
\[
       2^{-1/2}\bigl(t_+ + u_s^{B^{\otimes2}} s(t_+)\bigr)
\]
for a suitable phase choice. For words \(x,y\) in the two blocks
the first component has middle signs \(x_n,-y_1\). The second
reverses both signs and interchanges the Fibonacci factors.
The tenth power of the crossing acts trivially on both Fibonacci
factors and contributes on each component the phase
\(\omega^{-x_ny_1}\). Thus the whole code is preserved.
Fixing unit vectors in the Fibonacci factors and varying the two
boundary signs gives the complex conjugate of the submatrix
in \eqref{eq:minor}, proving entanglement.

At \(n=3\) the local dimension is \(3\cdot2^2=12\).
The \(22\) vacuum sign words pair freely under the involution,
each pair contributing \(5^2\) maps. An arbitrary map on
one word determines the map on its opposite by interchanging the two
Fibonacci factors. The dimensions of the code and the vacuum space
are therefore \(144\) and \(275\), respectively. The code remains
proper for \(n\ge3\), since a weight-zero word and its opposite
give a vacuum in \(B^{\otimes n}\), and the two vacuum blocks
give an orthogonal sector.
\end{proof}

Both \(E\) and \(B\) lie in the neutral component. Neither is
required to generate the ambient category. At level fourteen the
particle realizing controlled-\(Z\) does generate its category.

\end{document}